\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,tikz,float}
\definecolor{ink}{HTML}{155962}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={Absolute Gram Rigidity and Linear-Time Participation Recovery in Rank Three}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\pos}{\Gr_{>0}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\R}{\mathbb R}
\allowdisplaybreaks
\begin{document}
\begin{center}

{\LARGE\bfseries Absolute Gram Rigidity and Linear-Time\\[4pt]
Participation Recovery in Rank Three}\\[9pt]
Adam Guetz\quad $\cdot$\quad Learned Response Labs\\[3pt]
{\small \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}\quad $\cdot$\quad December 18, 2026}
\end{center}

\begin{abstract}
How many columns must be rescaled to recover a positive Grassmannian
point from the participation ratio of its maximal minors? In rank three
on $n\ge6$ labels, two at a time are necessary and sufficient in the
worst case. For at least seven vectors in real three-space with every
triple independent, absolute inner products and ordered triple orientations
up to common reversal determine the Gram matrix. At six labels we use
a finite integer certificate. A fixed design combining both inclusion
laws uses at most $9n-11$ readings for $n\ge17$, optimal in order.
Consistency testing and recovery of a three-row representative take
linear time with unit-cost real arithmetic, comparisons and square roots.
With scalar access, every exact deterministic consistency test for this
design must read every entry on valid inputs. In arbitrary rank we obtain generic
recovery from pairs.
\end{abstract}

\section{Introduction and main results}
Let $A$ be a real $k$ by $n$ matrix whose ordered maximal minors are all
positive. Write $p_I$ for these minors divided by their sum. They specify a
point of $\pos(k,n)$ independently of its positively oriented row basis.
Scaling column $i$ by $x_i>0$ multiplies minor $I$ by $x^I=\prod_{i\in I}x_i$.
Our instrument returns one number,
\[
 R_p(x)=\frac{P_p(x)^2}{Q_p(x)},\qquad
 P_p(x)=\sum_I p_I x^I,\qquad Q_p(x)=\sum_I p_I^2 x^{2I}.
\]
Draw two bases independently with probabilities proportional to
$p_I x^I$. The response is the reciprocal probability that they
coincide. At a single setting this number is unchanged by every
permutation of the weights. It reveals neither which bases are likely
nor which columns occur together. Yet labeled interventions expose
two arrays of inclusion probabilities, one for the normalized minors
and one for their normalized squares. The squared weights give a projection
determinantal process.

The \emph{arity} of a measurement is the number of factors different
from one. Write $\mathcal O_d(p)$ for the response function restricted to
arity at most $d$, retaining the labels and factor values. Write $N(n)$
for the smallest number of fixed measurements of arity at most two that
identify every point of $\pos(3,n)$.
\begin{theorem}[Sharp rank-three recovery]\label{main}
For every $n\ge6$ on $\pos(3,n)$ the map $\mathcal O_2$ is injective
and $\mathcal O_1$ is not. Moreover
\[
 3n-9\ \le\ N(n)\ \le\
 \begin{cases}
  3\binom n2-2 & 6\le n\le8,\\
  6n+40 & 9\le n\le17,\\
  6n+9\lfloor n/3\rfloor-11 & n\ge18.
 \end{cases}
\]
For these designs, testing consistency and recovering a three-row
representative take $O(n)$ time and space with unit-cost real arithmetic,
comparisons, nonnegative square roots and scalar access.
\end{theorem}

\newpage
\noindent In particular $N(n)\le9n-11$ for $n\ge17$. The optimal constant is
open. Data are exact and labeled throughout. The next theorem supplies
a fixed core from which we can recover the other columns.

\begin{theorem}[Absolute Gram rigidity]\label{gram}
Let $u_1,\ldots,u_n$ and $v_1,\ldots,v_n$ be lists in $\R^3$, $n\ge7$.
Suppose every triple in each list is independent and, for one common
$\eta\in\{1,-1\}$, the ordered triple determinants satisfy
\[
 \operatorname{sgn}\det[v_i,v_j,v_k]
 =\eta\,\operatorname{sgn}\det[u_i,u_j,u_k]\qquad(i<j<k).
\]
If $|\langle u_i,u_j\rangle|=|\langle v_i,v_j\rangle|$ for every
$i,j$, including the diagonal, then their Gram matrices are equal.
\end{theorem}

Theorem~\ref{gram} does not assume that either Gram matrix is a
projection. It applies to every specified realizable uniform orientation
of triples in rank three. Without orientations, changing the sign of a
single vector generally changes the Gram matrix while preserving all
absolute inner products. The theorem says that orientation data rule out
even more general patterns of sign disagreement.

For a positive three-plane the orientation signs are given. The squared
law determines the shape of a seven-column core by Theorem~\ref{gram}.
It also lets us extend that core to a set of anchors with at most two
unrecovered columns between successive anchors. How much does it cost
to fill the gaps? One measured pair per missing column suffices. The
ordinary law supplies a linear form at each cut between groups of
columns. Differences of these forms recover the missing coordinates
locally, with at most one exceptional cut to handle separately.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Labels & Why pairs suffice & Why singles fail\\
\midrule
$6$ & Complementary triples and a sign check & Rational example\\
$7$ & Gram rigidity & Rational enclosure\\
$8$ and above & Gram rigidity & An antipodal argument\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Context.}
The extremal problem for this participation ratio asks which point maximizes
its unperturbed value \cite{cyclic}. Here we vary the point within its positive
column orbit and ask which initial point generated the responses. The same two powers
of the weights occur in Le Blanc's pressure approximation
\cite[Sec.~6.4]{leblanc}.
The correspondence between squared minors and projection determinantal
processes is classical \cite[Lemma~3.1 and Corollary~4.3]{two}.
Urschel et al.\ recover magnitudes from low-order principal minors and relate
sign recovery to cycles \cite[Proposition~1]{cycles}.
Chien and Waldron \cite{frames} use products around cycles to characterize
projective unitary equivalence of finite frames. Here the orientation
of a triple means the sign of a determinant. It is different from the
product of three inner products. Theorem~\ref{gram} uses the former
along with absolute Gram entries to recover even the individual signs.
Singer and Cucuringu \cite{singer} study rigidity for low-rank
completion from specified entries. Our observations supply magnitudes
of selected entries and the signs of maximal determinants. We make
no claim of priority.

\section{Absolute Gram rigidity}\label{rigidity}
Write $G,H$ for the two Gram matrices. Form a graph on the labels,
joining $i$ and $j$ exactly when $G_{ij}\ne H_{ij}$. Call such edges red.
A red entry is nonzero and changes sign. A common zero gives no edge.

\subsection{A test with two anchors}
On a set of four labels, replace $v_i$ by $s_i v_i$ with $s_i=\pm1$.
This switches the signs across the cut between the two sign classes.
Suppose that after this switch the two Gram matrices agree except
possibly at the pair $ij$. Write $a,b$ for the remaining labels.

\begin{lemma}\label{anchor}
If $s_i s_j=1$, the switched entry at $ij$ agrees as well.
\end{lemma}
\begin{proof}
The anchors are independent. Their matching Gram matrices allow an
orthogonal map $Q$ carrying $s_a v_a,s_b v_b$ to $u_a,u_b$.
It may reverse orientation. For $t=i,j$, the projection of $Qs_t v_t$
onto the plane of the anchors is determined by its two inner products
there. It agrees with the projection of $u_t$. Its perpendicular component
has the same length by equality of the norms. In the normal direction
$u_a\times u_b$ the relative sign is
\[
 \operatorname{sgn}
 \frac{\det[u_a,u_b,Qs_t v_t]}{\det[u_a,u_b,u_t]}
 =\eta\,\det(Q)\,s_a s_b s_t.
\]
Permuting a triple in both lists preserves the orientation ratio.
The two relative signs multiply to $s_i s_j$. Thus the perpendicular
components have the same product in the two lists, as do the inner
products in the anchor plane. Adding gives the assertion.
\end{proof}

\subsection{Two local restrictions}
A lone red edge on four labels is impossible by Lemma~\ref{anchor}
with no switches. Also, if a vertex $u$ has three red neighbors, those
four vertices form a red clique. To see this, count the red edges among
the three neighbors in Figure~\ref{stars}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.96,every node/.style={font=\small}]
\foreach \m in {0,1,2,3}{
 \begin{scope}[xshift=\m*3.5cm]
 \coordinate (u) at (0,.15);
 \coordinate (a) at (-1.02,-.55);
 \coordinate (b) at (0,1.35);
 \coordinate (c) at (1.02,-.55);
 \draw[red!65!black,line width=1pt] (a)--(u)--(b) (u)--(c);
 \ifnum\m>0 \draw[red!65!black,line width=1pt] (a)--(b);\fi
 \ifnum\m>1 \draw[red!65!black,line width=1pt] (b)--(c);\fi
 \ifnum\m>2 \draw[red!65!black,line width=1pt] (a)--(c);\fi
 \foreach \p in {a,b,c,u} \fill[ink] (\p) circle(2.5pt);
 \node[right=2pt,fill=white,inner sep=1pt] at (u) {$u$};
 \node[above] at (b) {$v$};
 \node[below] at (0,-.69) {\ifnum\m<3 excluded\else allowed\fi};
 \end{scope}}
\end{tikzpicture}
\caption{Sign disagreements on a vertex and its three neighbors.
The number of edges among the neighbors increases from zero to three.
Only the complete graph passes the local test.}\label{stars}
\end{figure}

\begin{enumerate}
\item With no leaf edges, switch $u$. All entries now agree.
Equal spanning Gram matrices imply a single orthogonal alignment,
so the four determinant ratios must have the same sign. Switching $u$
reversed the three containing it and left the fourth unchanged.
\item With one leaf edge, switch $u$. Only the leaf edge remains red.
Neither endpoint was switched, contradicting Lemma~\ref{anchor}.
\item With two leaf edges, switch $u$ and the leaf $v$ common to them.
Only $uv$ remains red. Both endpoints were switched, again contradicting
Lemma~\ref{anchor}.
\end{enumerate}
In each switch every edge crossing the cut was red. In the last case
$uv$ lies inside the switched set. Common zeros cause no exception.

\subsection{The global argument}
\begin{proof}[Proof of Theorem~\ref{gram}]
Suppose the graph has an edge. If it contains a triangle, take a maximal
clique $C$ containing that triangle. A vertex outside $C$ adjacent to
$u\in C$ would be adjacent to every other member of $C$ by the local
clique restriction at $u$. This contradicts maximality. Hence no edges
leave $C$. Any two nonadjacent vertices outside it would form a lone-edge
quartet with two vertices of $C$. The graph is therefore a disjoint
union of two cliques, allowing an empty part.

If there is no triangle, each degree is at most two. The endpoints of
an edge together have at most two further neighbors, leaving at least
$n-4\ge3$ vertices adjacent to neither endpoint. Every pair of these
vertices must be adjacent by the lone-edge restriction, giving a triangle.

In the two-clique case switch the second list on one clique. Its new
Gram matrix $H'$ agrees with $-G$ off the diagonal. Consequently
\[
 n=\operatorname{rank}(2\diag(G_{11},\ldots,G_{nn}))
   =\operatorname{rank}(G+H')\le 3+3.
\]
This is impossible for $n\ge7$.
\end{proof}

At six labels a cycle of length six satisfies both local restrictions.
Also, the final rank inequality would allow equality. These are limits
of the argument. Section~\ref{six} uses additional observations.

\section{Participation measurements and moment recovery}
\begin{lemma}\label{decoder}
For positive weights on a known collection of distinct subsets, normalized to
sum one, $\mathcal O_d$ is equivalent to the two arrays
\[
 m_J=\sum_{I\supseteq J}p_I,\qquad
 h_J=\sum_{I\supseteq J}p_I^2,\qquad |J|\le d.
\]
\end{lemma}
\begin{proof}
Hold all but one free variable fixed at positive values. If membership in the
remaining coordinate varies on the support, the slice is
$(a+bt)^2/(c+et^2)$ with all four coefficients positive.
The denominator is positive on the real axis. The unique real zero of the
rational function is therefore $-a/b$, with multiplicity two. Equality of
positive-input data gives equality as rational functions. Hence the ratio of
the two numerator square roots at any two positive inputs is determined.
For a loop or coloop the corresponding ratio for $P_p$ is respectively one
or the ratio of the inputs, known from the support.

Move from $\mathbf1$ to a desired point of a face one axis at a time.
Multiplying the ratios recovers $P_p$ since $P_p(\mathbf1)=1$. Division
gives $Q_p$. Their expansions in the variables $x_i-1$ and $x_i^2-1$,
respectively, have coefficients $m_J$ and $h_J$. Restriction to a face keeps
exactly the terms supported there, giving the converse.
\end{proof}
\subsection{From squared moments to a Gram matrix}\label{proj}
Orthonormalize the rows by $U=(AA^T)^{-1/2}A$ and put $K=U^TU$.
By Cauchy--Binet and the determinant lemma,
\[
 \sum_I\frac{p_I^2}{h_\emptyset}\prod_{i\in I}(1+z_i)
 =\det(I_k+U\diag(z)U^T)
 =\det(I_n+\diag(z)K).
\]
Coefficient comparison gives $h_J/h_\emptyset=\det K_{JJ}$. Thus the
diagonal and all $|K_{ij}|$ are known.
In rank three the columns of $U$ have positive ordered triple determinants,
because the normalizing matrix has positive determinant. For $n\ge7$,
Theorem~\ref{gram} now gives $K$ itself. Its image is the initial row
space. This establishes the upper bound in arity at these sizes.

\paragraph{Why the support geometry matters.}
Divide six labels into three pairs. Give the eight triples selecting one
element per pair weights $1+\epsilon(-1)^r$, where $r$ counts second choices
and $0<\epsilon<1$. Give every other triple weight one, then normalize.
Changing the sign of $\epsilon$ preserves both arrays through order two.
Indeed a prescribed pair of labels either misses all eight triples or leaves
one choice free, so the odd terms cancel. The same reasoning covers smaller
sets. These unrestricted positive arrays need not be Grassmannian points.

\section{Pair recovery on six labels}\label{six}
Let $p,q$ have the same pair data in $\pos(3,6)$. For a triple $T$, the
only triple avoiding $T$ is $T^c$. Inclusion--exclusion yields
\[
 p_T+p_{T^c}=1-\sum_{i\in T}m_i+\sum_{\{i,j\}\subset T}m_{ij}.
\]
The square sum has the same formula with $h_\emptyset,h_i,h_{ij}$.
For sum $a$ and square sum $b$ the two values are
$(a\pm\sqrt{2b-a^2})/2$. Thus the data leave at most ten binary choices.
One can reconstruct by testing these assignments against the moments and
Pl\"ucker equations. The following argument shows that only one distinct vector survives.

Let $z^*_I=z_{I^c}$, $d=p-q$, and $w=p+p^*=q+q^*$. Write $V$ for the
pair versus triple containment matrix. We have
\begin{equation}\label{mom}
 d^*=-d,\quad w^*=w>0,\quad Vd=0,\quad V\diag(w)d=0.
\end{equation}
Indeed $w_I d_I=p_I^2-q_I^2$ on exchanged entries and both sides vanish on
unchanged entries.

For a label $i$ and four others $a<b<c<e$, sort every subscript and define
\[
 F(z)=z_{iab}z_{ice}+z_{iae}z_{ibc}-z_{iac}z_{ibe},\qquad
 B_F(u,v)=F(u+v)-F(u)-F(v).
\]
The three terms acquire the same sorting sign in the Pl\"ucker relation.
Consequently $F(p)=F(q)=0$, so $B_F(p+q,d)=0$. Complementation
exchanges the common and missing labels and reverses the factors in each
product. Applying the same calculation to the complements and using
$d^*=-d$ gives $B_F(p^*+q^*,d)=0$. Adding gives
\begin{equation}\label{polar}
 B_F(w,d)=0 \qquad\text{for all 30 choices.}
\end{equation}
No decomposability of $w$ is required.

\begin{lemma}[Finite sign lemma]\label{sign}
If $d\ne0$ satisfies \eqref{mom} and \eqref{polar}, its first ten signs
in lexicographic order, up to common reversal, are
\[
\begin{array}{c|rrrrrrrrrr}
 I&123&124&125&126&134&135&136&145&146&156\\ \hline
 \operatorname{sgn}d_I&+&+&-&-&-&-&-&-&+&+
\end{array}
\]
\end{lemma}
\begin{proof}
We give the finite reduction and specify the exact certificate in Appendix~\ref{checks}. In the first ten coordinates, with the remaining ten given by
negative reversal, $Vd=0$ cuts out a five-dimensional space.
Intersect it with a closed coordinate orthant, allowing prescribed zeros.
The resulting cone is pointed. On an extreme ray the active coordinate
zeros must leave a line in the five-dimensional space. Otherwise a small
perturbation in both directions preserving the zeros splits the ray.
We therefore impose each set of four zeros and keep both orientations
whenever the kernel is one-dimensional. Additional compatible rays would
also be harmless since they lie in the cone.

The cone is generated by its rays, as is seen by slicing it at signed
coordinate sum one and taking the vertices of the compact slice.
For an exact sign word retain rays with compatible signs, requiring zero
at every prescribed zero. Their supports must cover every prescribed
nonzero. This suffices, by adding the rays. Moreover every vector with
that exact word is a strictly positive combination of \emph{all} retained
rays. Subtract a small positive multiple of their sum before decomposing
the remainder.

Stack \eqref{polar} and the last equation of \eqref{mom} as $L(w,d)$
with 45 entries. Write $e_j^+$ for the indicator of complementary pair $j$.
A row $y$ excludes a sign word if
\[
 y^T L(e_j^+,r)\ge0
 \quad\text{for all ten axes and every compatible ray }r,
\]
with at least one strict inequality. Indeed bilinearity and strict positivity
of the two sets of coefficients give $y^T L(w,d)>0$.
The accompanying integer check finds 60 oriented rays and 1,471 realizable
nonzero sign words up to reversal, counting all faces. The 30 supplied rows
exclude 1,470 of them. The sole remaining word is the displayed one.
\end{proof}

\subsection{The final triangle}
The word has no zeros. Hence $q=p^*$ and the squared singleton moments
give $K_{ii}=1/2$ for the projection in Section~\ref{proj}.
Exchange $p$ and $q$ if needed to orient the word as displayed.
For $T=\{i,j,k\}$, complete the rows of $U$ to an orthogonal matrix.
Jacobi's complementary minor identity for that matrix, whose inverse is
its transpose, identifies the absolute determinant of the complementary
rows on $T$ with that of $U$ on $T^c$. Thus
\[
 \frac{p_T^2-p_{T^c}^2}{h_\emptyset}
 =\det K_{TT}-\det(I-K)_{TT}
 =4K_{ij}K_{jk}K_{ki}.
\]
In these two determinants the diagonals agree and the off-diagonals
change sign, leaving only the cubic term.

Every cyclic neighbor entry $K_{ij}$ is positive. To see this, contract
the unit exterior product of the three rows of $U$ by the coordinate vectors
$i,j$ and take the inner product. The pairwise wedges of the rows are
orthonormal, giving $K_{ij}$. In coordinates the same inner product is
\[
 \sum_{\substack{|S|=2\\S\cap\{i,j\}=\emptyset}}
 \det U_{[i,S]}\det U_{[j,S]},
\]
where $S$ is increasing and the distinguished column comes first.
For neighbors the sorting signs agree, even across the cyclic seam
where the two moves differ by two positions.

Now $d_{123},d_{345},d_{156}$ are positive since $345$ complements $126$.
The triangle identity forces $K_{13},K_{35},K_{15}>0$ respectively.
The triangle $135$ would then have positive difference, contrary to
Lemma~\ref{sign}. This gives the claimed injectivity.

\section{The necessity of pairs}\label{sharp}
For any common positive scale of the minors, let $M_i,H_i$ denote the
sums of incident minors and their squares, and $M,H$ the corresponding
totals. Rescaling just column $i$ gives
\[
 R_i(t)=\frac{(M+(t-1)M_i)^2}{H+(t^2-1)H_i}.
\]
A label permutation preserves the totals. If it also fixes the two arrays
of incident sums, every labeled singleton curve stays unchanged.
We will use cyclic shifts and reflections. On triples a cyclic shift incurs
an even sorting permutation, and reflection contributes only a common
orientation reversal.

\subsection{Six labels}
Here is a rational example. Start with
\[
 A_0=\begin{pmatrix}1&1&1&1&1&1\\2&1&-1&-2&-1&1\\0&1&1&0&-1&-1\end{pmatrix}.
\]
Multiply on the right by the identity with its principal block on
positions $1,3$ replaced by
$\frac1{10001}\left(\begin{smallmatrix}9999&200\\-200&9999\end{smallmatrix}\right)$.
The first ten minors, in our usual order and scaled by
$10001/2$ are
\[
 (10001,20198,20398,10399,20002,30003,20002,19798,19598,9599).
\]
The last ten are their reversal, by direct expansion.
Cyclically moving the first column to the end preserves positivity and
permutes these minors. The new $123$ minor is the old $234$ minor, so the
two normalized points differ. Both have equal complementary entries,
hence all incident weight fractions and incident square fractions equal
one half. Their baseline participation agrees. Thus both lists give
$R_i(t)=R_i(1)(1+t)^2/(2(1+t^2))$ for every $i$.

\paragraph{An entire family.}
The collision persists beyond finite label symmetries. In a chart with
odd columns reduced to the identity, requiring the even columns to form
an orthogonal matrix makes the row space orthogonal to its alternating
column-sign transform. This is the condition
$A\diag(1,-1,1,-1,1,-1)A^T=0$, satisfied by $A_0$.
By complementary orthogonal minors every nearby point in this
three-dimensional orthogonal family has equal complementary entries.
Strict positivity persists locally. On an open patch of maximal
differential rank of the baseline statistic its level sets have dimension
at least two by constant rank. All singleton curves agree along each
such level set. No finite relabeling orbit exhausts it.

\subsection{Generic ambiguity from nine labels onward}
For normalized minors the entire singleton instrument factors through
$(m_i,h_i)_{i=1}^n$ and $h_\emptyset$. The two independent constraints
$\sum_i m_i=3$ and $\sum_i h_i=3h_\emptyset$ leave at most $2n-1$
coordinates. This moment map is rational in the chart with the first
three columns reduced to the identity. Its maximal-rank locus is dense
and open, since a nonzero maximal minor of its derivative stays nonzero
off a proper algebraic subset. The chart has $3(n-3)$ free entries and
strict positivity is open. By constant rank, the moment fibers there
have local dimension at least
\[
 3(n-3)-(2n-1)=n-8.
\]
Consequently for $n\ge9$ the singleton responses agree along
positive-dimensional families through generic points. The reflection
argument that follows also handles eight labels and locates collisions
arbitrarily close to the regular plane.

\subsection{Eight or more labels}
Index labels modulo $n$ and reflect by $i\mapsto-i$. Write
$m=\lfloor(n-1)/2\rfloor$ for the number of transpositions.
The even and odd eigenspaces of this coordinate permutation have
dimensions $n-m$ and $m$. Let $W$ be spanned by the constant vector
and the cosine and sine vectors at angles $2\pi i/n$. The cyclic
ordering of the circle gives strictly positive ordered minors.
Two spanning directions are even and one is odd.

In the graph chart $X:W\to W^\perp$, take maps interchanging the
two parities. Their space has dimension
\[
 D=2(m-1)+(n-m-2)=n+m-4.
\]
Reflection sends the graph of $X$ to that of $-X$. On a sufficiently
small sphere centered at zero all graphs remain strictly positive.
Normalize the minors to sum one. For each transposition $(i,j)$ record
$M_i-M_j$ and $H_i-H_j$ in one fixed order. Fixed labels impose no
condition. This gives a continuous odd map from the sphere into
$\R^{2m}$. Since $n-m\ge5$, we have $D-1\ge2m$.
The Borsuk--Ulam theorem gives a zero, restricting to a subsphere of
dimension $2m$ if needed. The opposite graphs there are distinct and
their singleton curves coincide.

\subsection{Seven labels}\label{seven}
Here $D=2m$, so the sphere falls one dimension short. Instead reflect
the labels $0,\ldots,6$ by $i\mapsto6-i$ and use unnormalized minors.
Let $F$ consist of the three differences $M_i-M_{6-i}$ followed by
the three differences $H_i-H_{6-i}$ for $i=0,1,2$.
We enclose a zero in a rational box where two reflected minors differ.

In a $3$ by $7$ matrix vary the six entries with zero-based row-major
indices $6,18,10,4,3,14$, in that order. The center is given in
Appendix~\ref{checks}. Denote its six free entries by $c$ and set
$\rho=10^{-10}$. On the closed sup-norm ball of radius $\rho$, all
entries have absolute value below two. A determinant, a first partial
and a second partial are therefore bounded in absolute value by
$48,8,2$, respectively. For a squared determinant the second partial
bound is $2(8^2+48\cdot2)=320$. Counting all 35 triples conservatively
gives the bound $11200$ for each second partial of each component of $F$.

The rational checks in Appendix~\ref{checks} give, with $C=DF(c)^{-1}$,
\[
 \|CF(c)\|_\infty<\rho/2,\qquad
 L=36\cdot11200\cdot\rho\,\|C\|_\infty<1/2.
\]
Here the matrix norm is the maximum absolute row sum. The factor 36
counts six increments per partial and six partials per row. Thus
$x\mapsto x-CF(x)$ has Lipschitz constant at most $L$ and maps the
ball into itself. Its fixed point satisfies $F=0$.
Every center minor exceeds $1/5$ and the absolute difference between
minors $016$ and $056$ exceeds $1/10$. Each minor varies by at most
$48\rho$, so strict positivity and the difference persist.
The two lists have equal totals and differ projectively. This supplies
the remaining singleton collision.

\section{Optimal-order measurement complexity}\label{design}
We count scalar responses at fixed positive settings, including the baseline.

\subsection{Scalar decoding and measurement costs}\label{levels}
\paragraph{Four levels on a line.}
For two nonconstant candidate slices, clearing denominators and
rescaling the coefficients gives the polynomial
\[
 (1+rt)^2(1+vt^2)-c(1+st)^2(1+ut^2),\qquad r,s,u,v,c>0.
\]
If nonzero with four distinct positive roots, it has degree four
and strictly alternating coefficients. Exchange candidates to make
the constant positive.
Then $c<1$ and the linear coefficient gives $r<cs<s$. The cubic and
quartic terms give $rv<csu$ and $r^2v>cs^2u$, a contradiction.
So four positive levels determine
the slice. Comparing with a constant requires only a quadratic.

Take the smallest sampled factor as the unit by absorbing it into
the column. At relative factor $1+s$ write $r_s=R(1+s)/R(1)$.
If membership varies, the ordinary and squared inclusion probabilities
$b,d\in(0,1)$ at factor one satisfy
\[
 r_s=\frac{(1+sb)^2}{1+s(s+2)d},\qquad
 \frac{r_s-1}{s}+w_sd=2b+sb^2,\qquad w_s=(s+2)r_s.
\]
Any two offsets $0<u<v$ express $b$ and $b^2$ as affine functions
of $d$. Equating the square of the first to the second gives a genuine
quadratic or linear equation. Indeed if $b$ is constant then
$vw_u=uw_v$, so the slope for $b^2$ is $w_u/u>0$. Thus three
levels leave at most two possible slices. A fourth selects at most
one after checking admissibility and all the equations.

\paragraph{Which columns to measure.}
For any known support of fixed rank $k$, measure the baseline and
factors $2,3,4$ on the first $n-1$ singleton lines.
Write $\widehat h_J=h_J/h_\emptyset$, where $h_\emptyset=1/R_p(\mathbf1)$.
On line $i$ the two probabilities are $m_i,\widehat h_i$.
Recover the last singleton by $\sum m_i=\sum\widehat h_i=k$.
For each chosen pair $i<j$, fix $x_i=2$ and measure $x_j=2,3,4$.
The value at $x_j=1$ is known, and now
\[
 b=\frac{m_j+m_{ij}}{1+m_i},\qquad
 d=\frac{\widehat h_j+3\widehat h_{ij}}{1+3\widehat h_i}.
\]
These formulas also apply when membership is fixed, with the known
probabilities zero or one. Each selected pair costs three readings
beyond the shared $1+3(n-1)$.

\subsection{Recovering a fixed core and extending it}
In rank three call a column an \emph{anchor} once we know its
coordinates in a common oriented orthonormal frame. Read all 21 pairs on seven
labels. Section~\ref{proj} gives the norms and absolute inner products.
Theorem~\ref{gram} gives the signed Gram matrix without requiring
orthonormal rows on the core. Enumerate signs, realize the first
three columns from their positive definite Gram matrix, and solve for
the rest using products with those three. Check all core products and
ordered triple signs. The core has fixed size.

\paragraph{Four pairs per additional anchor.}
At a new label any two possible columns $x,y$ satisfy
$\langle a,x-y\rangle\,\langle a,x+y\rangle=0$ for each of four
fixed core anchors $a$. Five anchors would give $x=\pm y$ by
pigeonhole \cite{phase}. Here at most two annihilate $x+y$, since
three would force $y=-x$, reversing orientation with any two anchors.
Thus two annihilate $x-y$, even if some products vanish. The
projections onto their plane agree. Equal norms give the absolute
height and orientation fixes its sign. Hence $x=y$. Try the eight
sign choices against the first three anchors and check the fourth
magnitude, norm and orientations within these five labels.

\paragraph{Between two neighbors.}
With $[a,b,c]=a\cdot(b\times c)$, exterior Parseval gives
\[
 K_{ij}=\sum_{k<l}[u_i,u_k,u_l]\,[u_j,u_k,u_l].
\]
Indeed the vectors $u_k\times u_l$ are the columns of the second
exterior power of $U$ in oriented orthonormal bases. Their outer
products sum to $I_3$ by $UU^T=I_3$. For neighbors every nonzero
summand is positive, including at $(n,1)$ since crossing two columns
is even. If both neighbors are anchors, the two
signed inner products, norm and orientation determine the column.

\subsection{The geometry of the ordinary inclusion law}
For the row-orthonormal frame put
\[
 Z=\sum_{i<j<k}[u_i,u_j,u_k],\quad S=\sum_i u_i,\quad
 H=\sum_{i<j}u_i\times u_j,\quad P_j=\sum_{i<j}u_i.
\]
Cauchy--Binet gives $Z=\sqrt{R_p(\mathbf1)}$. In $S\cdot H$ each
ordered triple occurs with signs $+,-,+$, so $S\cdot H=Z$. Expanding the inclusion probabilities gives
\begin{equation}\label{prefix}
 Zm_j=u_j\cdot(H-2P_j\times S),\qquad
 Zm_{ij}=\Bigl[u_i,u_j,S-2\!\sum_{i<k<j}u_k\Bigr]\quad(i<j).
\end{equation}
For example $u_j\cdot(P_j\times S)$ retains only the terms
$[u_j,u_i,u_k]$ with $i<j<k$. The first correction reverses the terms with one label on each side
of $j$. The second reverses those with the third label between $i$
and $j$. In particular $Zm_{\{i,j\}}=[u_i,u_j,S]>0$ for neighbors
in cyclic order, including $(n,1)$.

Suppose $1,2,3$ are anchors and their three pairs have been read.
Equation~\eqref{prefix} gives $S$ from the three independent cross
products of these columns, using the known correction $2u_2$ for
pair $(1,3)$. The first three
singleton equations also give $H$, but we need only the following forms.

At a cut between two columns let $P$ be the sum of the preceding
columns, starting at label one. Define a linear form
\[
 L_P(v)=\frac{v\cdot H-2[v,P,S]}{Z},\qquad L_P(S)=1.
\]
Replacing $P$ by $P+S$ leaves the form unchanged, so cuts are
well defined around the cycle. At either cut next to $u_j$ its
value on $u_j$ is $m_j$, since $[u_j,u_j,S]=0$. Moving a cut
past a block changes the form by a quantity depending only on the
sum of that block. This is what lets us recover each group locally.

\subsection{Reconstruction from spaced anchors}\label{spacing}
Assume $1,2,3$ are known with their pairs, and each gap between
successive anchors in cyclic order contains at most two other labels.
Assign the first of two to the left anchor and the second to the
right. Assign a lone label to the left. Measure each assigned pair.
Cut between groups, so that a group has the form $x,a,y$ with
anchor $a$ and either or both flanks possibly absent.

\begin{center}
\begin{tikzpicture}[x=1.25cm,y=.65cm,font=\small]
\draw[black!25] (0,0) -- (6,0);
\foreach \i/\lab in {0/c,3/a,6/b}{
 \fill[ink] (\i-.08,-.15) rectangle (\i+.08,.15);
 \node[above=2pt] at (\i,0) {$\lab$};}
\foreach \i/\j in {1/0,2/3,4/3,5/6}{
 \draw[ink,thick,->,shorten >=4pt] (\i,0) -- (\j,0);
 \filldraw[draw=ink,fill=white,thick] (\i,0) circle[radius=2.5pt];}
\node[above=2pt] at (2,0) {$x$};
\node[above=2pt] at (4,0) {$y$};
\foreach \i in {1.5,4.5} {
 \draw[black!75,densely dashed] (\i,-.4) -- (\i,.6);
 \node[below] at (\i,-.36) {cut};}
\end{tikzpicture}\\[-2pt]
{\small Each arrow gives one measured pair. The cuts isolate $x,a,y$ at anchor $a$.}
\end{center}

\paragraph{Determine the forms at the cuts.}
Write $L_-,L_+$ for the forms just before and after the group.
Moving the cut from the anchor past each flank gives
\[
 L_-(a)=m_a-2m_{xa},\qquad L_+(a)=m_a-2m_{ay},
\]
where a missing flank contributes zero. Both corrections subtract
because $[x,a,S]=Zm_{xa}$ and $[a,y,S]=Zm_{ay}$. Thus at a cut
between groups with anchors $a,b$ we know the values of the same
form on $a,b,S$. They determine it unless $[a,b,S]=0$.

\newpage
\noindent\emph{At most one cut is exceptional.} Its gap must be nonempty.
Write $S=\lambda a+\mu b$. The strictly positive neighbor determinant
at the first intervening label with $a$ gives $\mu>0$, and the one
at the last with $b$ gives $\lambda>0$. Every other consecutive pair
of anchors in cyclic order has positive determinant with $S$. Indeed
neither $a$ nor $b$ lies inside that other gap, and at least one is
distinct from both its endpoints.

\paragraph{Determine the group sum.}
Put $w_a=S-(a\cdot S)a/\|a\|^2$. This is nonzero by the strict
neighbor determinant. Each flank $v$ has the form
\[
 v=v^0+t_vw_a,\qquad v^0\perp w_a.
\]
We know $a\cdot v$ by positivity of the neighboring inner product
and $[a,v,S]$ from the signed neighbor identity. These two values
are unchanged on replacing $v$ by $v^0$. They determine $v^0$
in $w_a^\perp$ because $a,S\times a$ form a basis there.
The group sum is therefore $F_a+T_aw_a$, with
$F_a=a+\sum_v v^0$ known and $T_a=\sum_v t_v$ unknown.

For a group with both cuts regular, identify linear forms with
vectors by the dot product. Subtracting the two forms gives
\[
 \frac Z2(L_--L_+)=(F_a+T_aw_a)\times S .
\]
If $a\cdot S\ne0$, then $w_a\times S\ne0$, so this determines
$T_a$. If $a\cdot S=0$, then $w_a=S$. Now compute each
$t_v$ directly as $m_v-L_\pm(v^0)$ using the cut next to $v$,
since $L_\pm(S)=1$.

If there is an exceptional cut, postpone its two groups. Subtract
all other group sums and the two fixed parts $F_a,F_b$ from $S$.
The remainder is $T_aw_a+T_bw_b$. In the common plane of $a,b,S$,
the nonzero directions $w_a,w_b$ are perpendicular to distinct
independent anchors. Hence they are independent, and both totals
are determined.

\paragraph{Separate the flanks.}
With one flank its height is $T_a$. With two, their norms give
$p=t_x^2$ and $q=t_y^2$. If $T_a\ne0$, use
$t_x=(T_a^2+p-q)/(2T_a)$ and $t_y=T_a-t_x$. When $T_a=0$,
the three vectors $x^0,a,y^0$ lie in $w_a^\perp$, so
\[
 0<[x,a,y]=t_x[w_a,a,x^0+y^0].
\]
Strict positivity fixes the sign of $\sqrt p$ even in this case.
Thus no choice has to be propagated from one group to the next.

\subsection{Measurement count and optimality in order}
\paragraph{Six through eight labels.}
Omit the $n$ pairs in a triangle on $1,2,3$ with all remaining labels
attached to $1$ as leaves. Read every other pair by the rule above.
For the missing pairs solve
\[
 \sum_{j\ne i}m_{ij}=2m_i,\qquad
 \sum_{j\ne i}h_{ij}=2h_i.
\]
The leaf equations determine the pendant edges and the triangle
incidence matrix has determinant of magnitude two.
The inputs are fixed in advance. Their number is
\[
 1+3(n-1)+3\left(\binom n2-n\right)=3\binom n2-2.
\]
Here one can enumerate a bounded number of signs for the whole
Gram matrix and check each resulting frame against the readings.
At six labels keep the ordinary moments in this check and apply
Section~\ref{six} for uniqueness. At seven and eight use
Theorem~\ref{gram}.

\paragraph{Nine or more labels.}
For $9\le n\le17$ take seven anchors including $1,2,3$. Fill the
five gaps starting at label 3 in cyclic order, placing two unchosen
labels at a time until all $n-7$ have been assigned. The seven
anchors require 21 pairs, and every other column needs one. This gives
$1+3(n-1)+3(21+n-7)=6n+40$ readings.

For $n\ge18$ start with $s=\lfloor n/3\rfloor+1$ anchors including
$1,3$ but omitting $2$. Place the other $n-s-1$ labels in the remaining
$s-1$ gaps, possible since $n\le3s-1$. Fill these gaps in the
same order starting at label 3. Read all pairs on the first seven
anchors and four pairs to the first four for each extra anchor.
Read pairs $(1,2)$ and $(2,3)$ to align column 2 between its neighbors. Pair $(1,3)$
is already in the core. Treat column 2 as an anchor from now on.
Section~\ref{spacing} fills the other gaps. In total we use
\[
 21+4(s-7)+2+(n-s-1)=n+3s-6
\]
pairs. With the shared measurements this is $6n+9\lfloor n/3\rfloor-11$
readings.

\paragraph{Work and output.}
The sign enumeration on the core has fixed size. Each measured pair
can be stored at its larger index in a list of bounded length, since
the four fixed anchors precede all additional ones and each column
has at most two neighbors. Each further anchor,
cut and group takes bounded work, including the two groups at a
possible exceptional cut. The result is a $3\times n$ frame, from
which any one projector entry or normalized minor takes constant
work. Appendix~\ref{consistency} gives a linear check of the data
and shows that consistency alone requires reading every entry on valid
inputs. Writing the explicit frame also takes linear time. These bounds
exclude bit cost, conditioning and listing all $\binom n3$ minors.

\paragraph{Measurement lower bound.}
For any fixed design the response map is continuous. An injection
into $\R^m$ with $m<3n-9$ would, after padding with zeros, give an
injection from a nonempty open chart of $\pos(3,n)$ in $\R^{3n-9}$
into the same Euclidean space with image of empty interior.
This contradicts invariance of domain, completing Theorem~\ref{main}.

\section{Higher ranks and open problems}
\begin{prop}\label{contraction}
Let $r=\min(k,n-k)\ge3$. Arity $r-1$ suffices on $\pos(k,n)$.
\end{prop}
\begin{proof}
After alternating column signs, orthogonal complementation sends
normalized positive coordinates to $q_J=p_{J^c}$ by complementary
orthogonal minors. The sign is absorbed because the sorting parity
of $J,J^c$ depends up to a constant on the sum of the indices in $J$.
Then $R_q(x)=R_p(1/x)$, since the common monomial cancels.
We may work at rank $r$.

Fix $r-3$ labels $S$ and send their factors simultaneously to infinity,
keeping at most two others free. The leading powers in the squared
numerator and denominator are both $2|S|$. The limiting response is
that of the triples with weights $p_{S\cup T}$. These are strictly
positive maximal minors after quotienting by the span of the columns
in $S$. Indeed put the columns of $S$ first, in increasing order.
The sign for sorting the combined columns factors over the remaining
columns $j$ as $(-1)^{|\{i\in S:i>j\}|}$. Apply these column signs and
choose the common orientation.

There are $n-r+3\ge6$ remaining columns. Theorem~\ref{main} gives
every ratio between two minors containing $S$. Any two $r$-sets
differing by one exchange share such an $S$. Exchange paths connect
all $r$-sets, giving the normalized vector. The limit can equally be
read from leading coefficients of the decoded polynomials.
\end{proof}

\newpage
\subsection{Generic pair recovery}
\begin{prop}\label{generic}
For $1\le k<n$ and $n\ge3$, a point in a dense open subset of
$\pos(k,n)$ is uniquely determined among all points of that cell by
$\mathcal O_2$.
\end{prop}
\begin{proof}
Use the projection $K$ from Section~\ref{proj}.
For each $i\ne j$ require $\sum_{\ell\in S}K_{i\ell}K_{\ell j}\ne0$
for every nonempty $S$ outside $\{i,j\}$. These are generic conditions.
For one such condition choose $\ell\in S$ and a rank-one projection on a
vector with support exactly $\{i,j,\ell\}$. Add $k-1$ coordinate directions
outside the triple if $k\le n-2$. For $k=n-1$ use the orthogonal complement
of the rank-one projection instead. Only one summand survives.
These witnesses need not be positive. Clearing denominators in
$K=A^T(AA^T)^{-1}A$ gives finitely many nonzero polynomials whose product
cannot vanish throughout any open set of matrices with strictly positive
maximal minors.

All off-diagonal entries are nonzero by the singleton conditions.
In the identity
\[
 \sum_{\ell\ne i,j}K_{i\ell}K_{\ell j}/K_{ij}=1-K_{ii}-K_{jj}
\]
a competing projection can only flip signs of terms. A nonempty flipped
subset would sum to zero. Thus every triangle sign agrees. Fixing a reference
vertex shows the ratios of corresponding off-diagonal entries are $d_i d_j$
for vertex signs $d_i$. Such diagonal conjugation preserves all principal
minors. In particular we know the squared maximal minors and positivity
recovers their normalized square roots.
\end{proof}

\subsection{A sufficient size bound for pairs}
For $r=\min(k,n-k)\ge2$, arity two suffices whenever
\[
 n\ge 1+\binom{4r-4}{2r-3}.
\]
Here is a separate argument that uses no triple orientations.
As above we can pass to complementary projections and take two
$r$-dimensional frames with the same absolute Gram entries, every
$r$ columns independent. Match signs against a reference vector by
switching the second list. Color a pair among the remaining labels blue
if its entries agree, including common zeros, and red otherwise.
The elementary Ramsey bound gives a blue clique of size $2r-2$ or a
red clique of size $2r$. Indeed the bound $\binom{a+b-2}{a-1}$ for
clique sizes $a,b$ follows by separating the two color neighborhoods
of a vertex and using Pascal's recurrence.

In the red case switch the reference in the second list. Including it
gives $2r+1$ indices on which the two Gram matrices sum to a positive
diagonal matrix, impossible by rank. In the blue case the reference
gives $2r-1$ matching anchors. Align them orthogonally. For any remaining
corresponding vectors $x,y$, each anchor annihilates $x-y$ or $x+y$.
At least $r$ annihilate the same choice and span the space. Thus
$x=\pm y$, the real phase retrieval argument of \cite{phase}.
The squared maximal minors agree, which suffices by positivity.
For rank three this bound starts at 57. The orientation argument in
Theorem~\ref{gram} applies already at seven.

\paragraph{Beyond rank three.}
Generic recovery in Proposition~\ref{generic} need not extend to the
whole cell. At $n=2r$ with $r\ge4$, distinct positive $r$-planes can
agree on every pair experiment. Three columns suffice in every rank
\cite[Theorem~1]{three}. For $r=4$ the answer changes at nine labels.
The computer-assisted argument in \cite[Theorem~1]{four} gives sharp
arity two for $n\ge9$ in ranks four and $n-4$.

\paragraph{Open questions.} Do pairs suffice everywhere when $r\ge5$
and $n>2r$, starting with $\pos(5,11)$? How few fixed observations
are enough on the entire open cell? How does the inverse behave as some
minors become small? Even the elementary complementary-pair formula has a
square root at coincident values. A conditioning analysis would need to
account for the other equations at the same time.

\appendix
\section{Nonnegative boundary extension}\label{boundary}
The six-label argument has a boundary version. For a nonnegative
three-plane on six labels, pair responses determine the normalized
minors if the labels belonging to no basis (loops) and every basis
(coloops) are specified. In particular the cell need not be known
when neither type occurs.

The slice in Lemma~\ref{decoder} is nonconstant whenever membership
varies, since its squared numerator has a positive linear term and
its denominator has none. Thus the constant axes are detectable.
Knowing their types fixes their numerator ratios. The remaining
support is unnecessary for decoding. Equations~\eqref{mom}
and~\eqref{polar} continue to hold with $w\ge0$ and $w_j>0$
whenever $d_j\ne0$.

In the check of Lemma~\ref{sign}, require the strict inequality
on an axis where the sign word is nonzero. All other inequalities
remain weak. The check now eliminates 1,469 words. Besides the word
of Lemma~\ref{sign} it leaves
\[
 (+,0,0,-,0,-,0,0,0,+).
\]
For this sparse word use the relation
\[
 F(z)=z_{124}z_{256}+z_{126}z_{245}-z_{125}z_{246}.
\]
The zeros and complementary antisymmetry reduce its polarization to
\[
 0=B_F(w,d)=d_{126}w_{245}-d_{246}w_{125}.
\]
Since $d_{126}<0$ and $d_{246}=-d_{135}>0$, nonnegativity forces
$w_{245}=w_{125}=0$. In particular $p_{125}=0$. In this orientation
$d_{123},d_{156}>0$. The relation
\[
 p_{125}p_{136}=p_{123}p_{156}+p_{126}p_{135}>0
\]
contradicts this conclusion. For the full word the projection argument
still applies. Neighbor entries are nonnegative and the three strictly
positive triangle products force the participating neighbor factors
to be strictly positive. The fourth triangle gives the same contradiction.

Without the types, distinct single-basis points all have constant
participation one. More generally the sum of singleton probabilities
over varying labels gives the active rank, hence the number of coloops.
Their positions among the constant axes can be ambiguous. Moving the
forced labels changes only a common monomial, which cancels. To insert
one forced column, add a first row supported there with entry one, use
zero below it, and negate each old column to its right. The number of
old basis columns to its left determines the expansion sign. The product
with the signs on the right is independent of the basis, so a common
orientation choice restores positivity on the support. The construction
can be reversed and repeated to place two candidates in a common
convention, where the preceding argument applies.

\newpage
\section{Computational certificates}\label{checks}
\subsection{Six-label signs}
The companion directory \texttt{certificate/} contains
\texttt{separators.json} and \texttt{check.py}. The first 30 coordinates of
each row index the common label in increasing order and then the four-set
in lexicographic order. The last 15 index increasing pairs
lexicographically. All coefficients are integers of magnitude at most two.
Run \texttt{python3 check.py} from that directory with assertions enabled.
Only the standard library is needed. The script performs rational
elimination for each four-zero choice, enumerates the $3^{10}$ words
with the first nonzero sign fixed positive, and checks the separator
inequalities using integers.

As controls, \texttt{python3 controls.py} leaves 1,471 words with no
separators and 429 when the squared-moment coefficients are zeroed in
the supplied rows. This tests the particular certificate. It gives no
lower bound on what a different proof could achieve.
For the boundary check run \texttt{python3 boundary.py} from the
top level of the supplement. It enumerates the sign words by compatible unions
of ray supports with their signs retained.

\subsection{Seven-label enclosure}
The center of Section~\ref{seven} is $10^{-15}$ times the following
matrix, displayed transposed. Rows below correspond to column labels
$0$ through $6$.
{\small\[
\begin{pmatrix}
1024037136453686&1073791726932444&420401718438348\\
1142200634604083&743152338912312&893643413982381\\
918397151316908&-323526257262022&1145571284333948\\
708711387408575&-911543965027884&399519104411576\\
724081539652774&-1137842608486061&-386611657494464\\
909470560044673&-106634421701107&-786247453340903\\
910446069358761&504814296449552&-634354350873488
\end{pmatrix}.
\]}
The script \texttt{rank3/seven.py} computes the exact Jacobian by unit
forward differences for determinants (affine in each entry) and the
product rule for squares. It checks the rational inverse by multiplication
and the strict inequalities of Section~\ref{seven} independently of the
numerical search. The displacement, Lipschitz bound and center difference
$p_{016}-p_{056}$ are approximately $3.64\cdot10^{-15}$, $0.001915$ and
$0.10453$, respectively. The graph enumeration in \texttt{rank3/check.py}
checks the local rules but is optional for Theorem~\ref{gram}.

\subsection{Checking a reconstruction in linear time}\label{consistency}
To test whether given readings come from a positive three-plane,
reject failed equations, inadmissible roots and missing solutions in
the construction. At the bounded core retain all possible realizations
until they can be checked. For valid data the preceding arguments
always retain the true one. To exclude false positives it remains to
check positivity, row orthonormality and the readings themselves.

For positivity, check that the first three columns have positive
determinant and send them to the identity. Require every subsequent
column to have positive last coordinate and normalize it to
$(X_j,-Y_j,1)$ with $X_j,Y_j>0$. The triples with one initial
column require increasing $Y$, $X$ and $X/Y$. The first and last
conditions imply the middle one. All other ordered triples are
positive exactly when the consecutive slopes $\Delta X/\Delta Y$
strictly increase. Indeed every longer slope is a weighted average
of consecutive slopes on its interval, with positive weights.
All these tests take linear work.

\newpage
\paragraph{Checking the readings.}
Check $UU^T=I_3$ on the original frame. Compute $S,H$ by prefix
sums and check $R_p(\mathbf1)=(S\cdot H)^2$. Prefix differences
give each intervening sum in \eqref{prefix} in constant work.
These identities and the corresponding principal minors give the
two probabilities needed to check every reading by Section~\ref{levels}.

\paragraph{Every reading matters for consistency.}
Each entry lies on a sampled four-level line. This includes the
baseline and the level $x_j=1$ of each pair line, since the fixed
label $i<j$ has a measured singleton. Holding the other three
readings fixed leaves at most two possible values by Section~\ref{levels}.
Yet infinitely many nearby values are individually attainable.
Rescaling the moving column of the plane by factors near one traces
a nonconstant rational function, since only the numerator has a
linear term.

If a deterministic test skips an entry on a valid input, replace
that entry by an individually attainable value outside the finite set.
Even adaptive queries receive identical answers, so the test accepts
an inconsistent list. This proves the bound for testing the list.
It leaves open how many entries suffice for recovery of valid inputs.

\paragraph{Implementation.}
In \texttt{spaced.py} the first three core columns form a basis with
Gram matrix $G$. In this basis the frame $B$ satisfies $(BB^T)G=I_3$.
The minors in orthonormal coordinates are $\sqrt{\det G}$ times
the corresponding minors of $B$. The dense checks of all projector entries and normalized
minors in \texttt{examples.py} are outside the decoder.

In \texttt{singular.py} a positive 16-label plane has singleton
ratios $r_1=49/45$, $r_2=121/105$, $r_3=25/21$. The relation
$3r_1-8r_2+5r_3=0$ makes the linear system in $b,b^2,d$ singular.
The quadratic step recovers the line. The decoder uses 136 readings.

{\small\paragraph{A note on process.} Learned Response Labs is a research collaboration between the author and AI systems. The author designed and directed the research program. The proofs, text and software were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code). Earlier work underwent multi-model audits. A conversational AI system suggested several measurement designs and questions about the decoder. A separate OpenAI Codex session reviewed the final assembly. The author takes responsibility for the decision to circulate this work. The results are proof candidates pending external mathematical review. The accompanying ZIP contains the article source and checks.\par}

\end{document}